\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{array,booktabs,tabularx}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Hodge and Tate Conjectures for Motives of Type G2 and E8},
  pdfsubject={Hodge, generalized Hodge and Tate conjectures for Chow realizations of Yun's exceptional local systems},
  pdfkeywords={Hodge conjecture, generalized Hodge conjecture, Tate conjecture, G2, E8,
    exceptional motives, motivic Galois groups, Serre's question, geometric Satake}
}
\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Pm}{\mathbb P}
\newcommand{\Lef}{\mathbb L}

\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\IC}{\operatorname{IC}}
\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\CH}{\operatorname{CH}}

\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\tr}{\operatorname{tr}}

\numberwithin{equation}{section}

\title[Hodge and Tate conjectures for \(G_2\) and \(E_8\) motives]{The Hodge and Tate Conjectures for Motives of Type \texorpdfstring{\(G_2\) and \(E_8\)}{G2 and E8}}
\author{Dongzhe Zheng}
\hypersetup{pdfauthor={Dongzhe Zheng}}
\subjclass[2020]{14C15, 14C30, 14F20, 22E57}
\keywords{Hodge conjecture, generalized Hodge conjecture, Tate conjecture, exceptional motives, Serre's question, motivic Galois groups, geometric Satake}

\begin{document}
\begin{abstract}
We prove the rational Hodge conjecture and the generalized Hodge conjecture for all tensor powers of the motives realizing Yun's \(G_2\) and \(E_8\) local systems at parameters where their Hodge groups equal the generic groups of the variations. On a common set of positive integer parameters of natural density one, all tensor powers of both motives satisfy the Tate conjecture at every coefficient prime \(\ell\). Chow idempotents on \(6\)- and \(58\)-dimensional smooth projective varieties over a number field cut out the two motives. The \(E_8\) motive has rank \(248\) and Hodge level \(58\), where level is the largest \(|p-q|\) among its Hodge types \((p,q)\). Its Hodge realization lies outside the tensor category generated by abelian varieties. Top-dimensional components of spaces of Hecke modification chains with fixed composite give algebraic correspondences from sources whose dimensions equal the Hodge levels of the constituents they realize. The algebraic Hodge tensors and their descent to a number field identify the split groups \(G_2\) and \(E_8\) as motivic Galois groups of numerical motives. This answers Serre's 1991 question without assuming the standard conjectures.
\end{abstract}
\maketitle

\section{Introduction}

In the proceedings of the 1991 Seattle conference on motives, Serre introduced Question~8.8 with the words \emph{La question suivante para\^it plus hasardeuse}. He asked whether a motive can have a simple motivic Galois group of type \(G_2\) or \(E_8\) \cite[\S8.8]{Serre}. Dettweiler and Reiter obtained \(G_2\) in Andr\'e's category of motivated motives \cite[Theorem~3.3.1]{DR}, \cite{AndreMotives}. Yun constructed families with Zariski-dense \(\ell\)-adic images in \(G_2\), \(E_7\) and \(E_8\), and explained how their argument yields the expected groups in the motivated category \cite[\S\S1.1--1.2 and Corollary~1.3]{Yun}, \cite[\S1.2.3]{YunPreprint}. The question for numerical motives asks for the group of tensor automorphisms of the Betti fibre functor on a category with algebraic correspondences. The standard conjectures would provide the comparison needed to pass to this category.

Let \(G\) be the split group of type \(G_2\) or \(E_8\) used to form the Hecke spaces. Write \(\widehat G\) for its split Langlands dual, obtained by interchanging roots and coroots in the root datum, and \(\rho_G\) for the half sum of the positive roots of \(G\). Let \(\theta\) be the coroot of its highest root. In both types the representation of \(\widehat G\) of highest weight \(\theta\) is quasi-minuscule: its nonzero weights form one Weyl group orbit. It has rank \(7\) for \(G_2\) and rank \(248\) for \(E_8\).

All Chow groups have rational coefficients. A relative Chow projector is a cycle on the relative self-product which is idempotent under composition of correspondences modulo rational equivalence. Its tensor powers are the exterior products of this cycle, viewed as projectors on the corresponding fibre powers. For a family \(X_G\) of relative dimension \(d\) with projector \(\pi_G\), write \(X_s=X_{G,s}\), \(\pi_s=\pi_{G,s}\), and \(V_s=\pi_s H^d(X_s,\Q)\). We use Betti cohomology at complex points. The Tate twist \(H(j)\) shifts each Hodge type by \((-j,-j)\) and the weight by \(-2j\). The Hodge group is the smallest rational algebraic subgroup of
\(\operatorname{GL}(V_s)\) containing the Hodge circle, which acts on
type \((p,q)\) by \(u^{p-q}\) for \(u\in S^1\). A Hodge-generic
parameter is one where this group agrees with the generic Hodge
group of its variation. The isotypic part of a representation
for an irreducible constituent is the sum of all subrepresentations
isomorphic to that constituent.

The Hodge coniveau of a pure Hodge structure is the largest integer \(c\) such that all its types \((p,q)\) have \(p,q\geq c\). A subspace of \(V_s^{\otimes n}\) has geometric coniveau at least \(c\) if its classes restrict to zero off a closed algebraic subset of codimension at least \(c\) in \(X_s^n\). The generalized Hodge conjecture asks for this support on every sub-Hodge structure of Hodge coniveau at least \(c\). Here the Tate conjecture asserts that the Galois-fixed classes on the projected \(\ell\)-adic cohomology, after the weight-zero twist, are spanned over \(\Q_\ell\) by cycle classes over the ground field.

\begin{introtheorem}\label{thm:hodge}
There are a number field \(K\), a nonempty open \(S\subset\Pm^1_K-\{0,1,\infty\}\), and for each of the two groups \(G\) a smooth projective family \(X_G\to S\) with a rational relative Chow projector \(\pi_G\). Its relative dimension \(d\) is \(6\) in type \(G_2\) and \(58\) in type \(E_8\).
\begin{enumerate}
\item The Betti summand of \((X_G,\pi_G)\) lies in degree \(d\). For every coefficient prime \(\ell\), the \(\ell\)-adic realization of \((X_G,\pi_G)(d/2)\) is Yun's quasi-minuscule local system over \(S\).
\item At every Hodge-generic \(s\in S(\C)\), the rational Hodge conjecture and the generalized Hodge conjecture hold for all tensor powers of \((X_{G,s},\pi_{G,s})\). Each isotypic component has geometric coniveau at least its Hodge coniveau. The transported tensors invariant under the split dual group \(\widehat G\) are algebraic at every geometric parameter of \(S\).
\end{enumerate}
\end{introtheorem}

\begin{introtheorem}\label{thm:tate}
For the families of Theorem~\ref{thm:hodge}, there exists one subset of the positive integers of natural density one on which the conclusions of Theorem~\ref{thm:hodge}\textup{(2)} hold for both groups and the Tate conjecture over \(K\) holds for every tensor power of either summand at every coefficient prime \(\ell\).
\end{introtheorem}

\begin{corollary}[Serre's question]\label{thm:serre}
For each of the two groups \(G\) there exist a number field \(K\), a smooth projective variety \(X/K\) of dimension \(d\), and a rational Chow idempotent \(\pi\) on \(X\) such that the weight-zero motive \((X,\pi)(d/2)\) generates a neutral Tannakian category of numerical motives over \(K\) with Betti fibre functor and motivic Galois group the split \(\widehat G\) over \(\Q\). Here \(d=6\) for \(G_2\) and \(d=58\) for \(E_8\).
\end{corollary}

Every Hodge-generic parameter in \(S(K)\) for the corresponding family supplies a motive in Corollary~\ref{thm:serre}. Theorem~\ref{thm:hodge} supplies the algebraic Hodge tensors, and the density theorem of Baldi, Binyamini and Urbanik supplies Hodge-generic rational parameters \cite[Theorem~6.6]{BBU}. Yun's containment of the arithmetic image in the exceptional group makes the invariant classes Galois fixed. Transfer descends their algebraic representatives to \(K\), and the trace pairing against algebraic adjoints identifies numerical and Betti homological equivalence on the generated category. Theorem~\ref{thm:tate} establishes Zariski density for the same Galois representations at a common set of integer parameters. In the proof, inertia supplies a regular unipotent and a Frobenius characteristic polynomial excludes the remaining proper subgroup. The polynomial is computed by intersection with the Frobenius graphs, so the same test works across coefficient primes.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{.26\linewidth}@{}}
\toprule
Work & Realization and group & Main geometric input \\
\midrule
Dettweiler--Reiter & \(G_2\) in the motivated category & Rigid local systems and middle convolution \\
Yun & Dense \(\ell\)-adic images of types \(G_2,E_7,E_8\) & Rigid Hecke eigensheaves \\
Severn & Algebraic \(G_2\)-invariant tensors on a Betti summand & Satake cycles at the identity position \\
This article & Split \(G_2\) and \(E_8\) as motivic Galois groups for numerical motives & Chow idempotents and invariant cycles \\
\bottomrule
\end{tabularx}
\end{center}

Dettweiler and Reiter also obtain \(G_2\) as a quotient of the group they attach to the algebraic tensors of a smooth projective variety over \(\Q\). Their statement on the generated category of Grothendieck motives assumes the standard conjectures \cite[Remarks~3.1.2 and 3.3.2]{DR}. Yun states the same distinction when formulating his \(\ell\)-adic main result \cite[\S1.2]{Yun}.

A symmetric form and an alternating three-form together define \(G_2\) on its rank-seven representation. The Lie bracket defines \(E_8\) on its rank-\(248\) adjoint representation. To determine these groups in a category of algebraic correspondences, we realize the full invariant spaces on the Chow summands of Theorem~\ref{thm:hodge}. For \(G_2\), Severn realized the cubic by a motivated class over \(\Q\) at rational parameters and all the transported invariant tensors by algebraic cycles on a cohomological summand over \(\C\) \cite[Theorems~A and B]{Severn}.

The adjoint Hodge structures have nonzero summands of types \((5,-5)\) in type \(G_2\) and \((29,-29)\) in type \(E_8\). For a group arising from weight-one Hodge structures, the types on its Lie algebra and on any quotient lie in \(\{(-1,1),(0,0),(1,-1)\}\). Thus the two realizations lie outside the Hodge tensor category generated by the cohomology of abelian varieties. The \(E_8\) motive has a one-dimensional space of holomorphic forms in degree \(58\) before its weight-zero twist.

A Hecke modification at \(s\) identifies two \(G\)-bundles away from \(s\). Its relative position records the local form of that identification. Write \(V_\theta\) for the quasi-minuscule representation and \(\IC^0_\theta\) for the intersection complex of the corresponding Schubert variety, normalized to have weight zero. Geometric Satake identifies tensor product of representations with convolution, denoted by \(\star\), which composes chains of modifications. The invariant tensors on \(V_\theta^{\otimes n}\) correspond to maps from the kernel of the identity modification to \((\IC^0_\theta)^{\star n}\). The fibre over the unit consists of \(n\)-step chains of the specified relative position whose composite has relative position zero. The composite therefore extends across the modification point and identifies the final bundle with the initial one. On the open where the endpoints are isomorphic to a fixed reference bundle, a frame records a choice of isomorphism to it. Composition also records the terminal frame. The top-dimensional components of this fibre represent the multiplicity space of the unit. Inserting frames at the intermediate bundles puts each component in the product of the one-step fibres. Taking its closure in the projective product and projecting to the Chow summand gives the desired Hodge tensor.

Yun's rigid construction follows work on exceptional monodromy by Katz, Gross and Savin, Frenkel and Gross, and Heinloth, Ng\^o and Yun \cite{KatzExponential,GrossSavin,FrenkelGross,HNY}. We use Yun's connected-stabilizer calculation to control boundary cohomology and remove the cellular contribution of the exceptional flag by a Chow idempotent. Severn's comparison at the identity gives the type \(G_2\) precedent for the invariant cycles \cite[\S3 and Appendix~A]{Severn}. Proposition~\ref{prop:framed-transfer} gives the transfer with all frames and computes its normalization at every terminal position.

For the generalized Hodge conjecture one keeps chains of a prescribed terminal position \(\mu\). The regular-unipotent limit gives the Hodge level of the corresponding constituent of highest weight \(\mu\). That level equals the dimension of the associated Schubert cell,
\[
                    d_\mu=\langle 2\rho_G,\mu\rangle.
\]
The top components over that cell give correspondences out of a smooth projective source of dimension \(d_\mu\). A smooth projective variety of dimension less than \(d_\mu\) has no cohomology of Hodge level \(d_\mu\), so the source has the smallest possible dimension. In ambient degree \(nd\) its correspondence gives support in codimension \((nd-d_\mu)/2\). For example, the tensor square of the rank-seven \(G_2\) representation occurs in degree \(12\).
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Constituent & Level \(d_\mu\) & Hodge coniveau \((12-d_\mu)/2\)\\
\midrule
Trivial representation & \(0\) & \(6\)\\
Rank \(7\) & \(6\) & \(3\)\\
Adjoint, rank \(14\) & \(10\) & \(1\)\\
Rank \(27\) & \(12\) & \(0\)\\
\bottomrule
\end{tabular}
\end{center}

In type \(E_8\) the family also gives a projective quotient of dimension \(66\). Its rational geometric motive is a direct sum of Tate motives and \(256\) copies of the \(E_8\) Chow summand tensored with the fourth power of the Lefschetz motive, the
Chow summand with realization \(H^2(\Pm^1,\Q)=\Q(-1)\). The adjoint part splits off in the Chow motive of every smooth projective resolution (Theorem~\ref{thm:resolution-summand}).

Section~\ref{sec:chow-carrier} constructs the Chow projectors and Section~\ref{sec:satake-cycles} constructs the correspondences. Section~\ref{sec:serre} proves Corollary~\ref{thm:serre} by descent of invariant classes. Section~\ref{sec:arithmetic} proves Theorem~\ref{thm:tate} using regular inertia and Frobenius traces.

\section{Conventions and the Hecke fibre}\label{sec:input}

We write \(\CH^j(Z)_{\Q}\) for codimension-\(j\) cycles on \(Z\) modulo rational equivalence with rational coefficients, and \(\Lef\) for the Lefschetz motive. A correspondence of codimension \(r\) from a smooth projective \(Y\) to a smooth projective \(X\) acts on \(H^i(Y)\) by pullback from \(Y\), cup product with the cycle class and pushforward to \(X\). It takes values in \(H^{i+2(r-\dim Y)}(X)(r-\dim Y)\). We use this cohomological convention through Section~\ref{sec:serre}. In the argument with fundamental diagonals in Section~\ref{sec:resolutions}, \(M(Z)\) denotes the covariant rational geometric motive of a proper scheme and \(h(Z)\) its Chow motive when \(Z\) is smooth projective.

Let \(G\) have one of the two types in Theorem~\ref{thm:hodge} and let
\(\widehat G\) be its split dual. Put \(C=\Pm^1-\{0,1,\infty\}\).
Write \(\mathcal B\) for Yun's stack of \(G\)-bundles with covered
parahoric level at \(0\), Iwahori level at \(1\), and the level at
\(\infty\) in \cite{Yun}. We use the numbering of \cite{YunPreprint}
for the framed fibres. After extending \(K\), the distinguished open is the classifying
stack \(\mathcal U=BA\) of a finite constant group \(A\), the automorphism
group of the reference bundle with its prescribed level structures.
The atlas \(\Spec K\to BA\) corresponds to the trivial \(A\)-torsor.
The kernel of the double cover at \(0\) gives an automorphism \(z\) of
order two of each bundle, compatible with pullbacks and central in
its stabilizer. On any realization on which \(z\) acts, the
\emph{genuine part} is the image of \((1-z)/2\), or equivalently its
\((-1)\)-eigenspace. Set \(D_A=\Q[A](1-z)/2\). The finite-group
calculation in Section~\ref{sec:chow-carrier} shows that \(D_A\) is
central simple of dimension \(m^2\). Over a coefficient field
splitting \(D_A\) its regular bimodule identifies with
\(\operatorname{End}(W)=W\otimes W^\vee\), where \(W\) is the genuine
simple module of dimension \(m\) and \(W^\vee\) its dual.

\subsection{Hecke spaces and normalization}

At \(x\in S\) a modification is an identification, away from \(x\), of two bundles preserving the indicated levels. Its relative position is a dominant coweight \(\lambda\) of \(G\). For a chain of modifications, the terminal position is the relative position of its composite arrow. Let \(\Gr_{\leq\lambda}\) denote the projective affine-Grassmannian Schubert variety, with open orbit \(\Gr_\lambda^\circ\) of dimension
\[
                         d_\lambda=\langle 2\rho_G,\lambda\rangle .
\]
Fix the initial bundle together with its framing. The resulting Schubert fibre is the Hecke fibre with one endpoint fixed. Its framing open consists of modifications whose terminal bundle is in \(\mathcal U\). Giving the terminal bundle a frame as well gives a finite cover with two framing actions. We denote the framed space of position at most \(\lambda\) by \(F^{\mathrm{fr}}_{\leq\lambda}\) and its exact-position open by \(F_\lambda^\circ\). A projective carrier is a projective variety on which a summand or a correspondence is realized.

The two framing actions give the genuine part the structure of a \(D_A\)-bimodule. The notation \((-)_{\mathrm{sc}}\) denotes the genuine part fixed by diagonal \(A\). On the regular bimodule it selects the identity line. The notation \(\IC_\lambda\) means the perverse intersection complex of \(\Gr_{\leq\lambda}\), obtained by intermediate extension of \(\Q[d_\lambda]\) from \(\Gr_\lambda^\circ\). We give it weight \(d_\lambda\). Its scalar Hecke evaluation is concentrated in degree zero. Twisting that evaluation by \((d_\lambda/2)\) gives the weight-zero Yun local system of highest weight \(\lambda\).

Let \(\theta\) be the coroot of the highest root of \(G\), regarded as a dominant coweight. It labels the seven-dimensional dual representation in type \(G_2\) and the adjoint in type \(E_8\). Put \(d=d_\theta\). In \(G_2\), if \(\alpha\) is short and \(\beta\) long, the highest root is \(3\alpha+2\beta\) and \(\theta=\alpha^\vee+2\beta^\vee\), giving \(d=6\). In type \(E_8\), \(\theta\) has height \(29\) in the dual root system, giving \(d=58\). Write \(\mathcal F\) for the closed flag orbit of a highest-root line in the adjoint representation of \(G\), and \(Y\to S\) for the Schubert blowup with one endpoint fixed. Section~\ref{sec:chow-carrier} constructs \(X\to S\) by normalizing in the framed cover and resolving. Section~\ref{sec:resolutions} constructs \(Z_s\) using four del Pezzo surfaces.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & \(G_2\) & \(E_8\) \\
\midrule
\(d=d_\theta=\dim X_s\) & \(6\) & \(58\) \\
\(\dim\mathcal F\) & \(5\) & \(57\) \\
\(|A|\) & \(8\) & \(512\) \\
\(m\) (degree of \(D_A\)) & \(2\) & \(16\) \\
Weight-zero twist on \(X_s\) & \((3)\) & \((29)\) \\
\(\dim Z_s\), weight-zero twist on its block & & \(66,\ (33)\) \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Inputs from Yun}

We give the locations in the first arXiv version \cite{YunPreprint} and in the published article \cite{Yun}, in that order.

\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(Y\arabic{enumi})}}
\item After the framing extension the open orbit is the neutral gerbe \(BA\). See \cite[Lemma~2.4.3]{YunPreprint} and \cite[Lemma~3.3]{Yun}.
\item Yun's odd Hecke eigensheaf gives a group-valued local system and a monoidal evaluation by framed fibres. See \cite[Theorem~3.2.2 and \S\S3.2.4, 3.4.4]{YunPreprint} and \cite[Theorem~4.2, Lemma~4.3 and \S4.4.2]{Yun}. For Betti evaluation see \cite[\S4.5.1]{YunPreprint} and \cite[\S5.6.1]{Yun}.
\item At the quasi-minuscule position the framed intersection-cohomology evaluation has a two-stratum model, with the identity modification as the vertex. See \cite[\S3.2.7]{YunPreprint} and \cite[\S4.2.3 and Proposition~4.4]{Yun}.
\item On the complement of the open orbit the central involution belongs to connected stabilizer inertia. See \cite[\S\S2.5.3--2.5.4]{YunPreprint} and \cite[\S\S3.4.1--3.4.2 and Lemma~3.5]{Yun}.
\item The lift-square form on \(A/\langle z\rangle\) is half the normalized coroot norm modulo two. See \cite[Lemma~2.3.2]{YunPreprint} and \cite[Lemma~2.6(1) and (2.5)]{Yun}.
\item The identity line in the genuine frame bimodule extracts the rational scalar realization. See \cite[\S3.3.2 and Proposition~3.3.3]{YunPreprint} and \cite[\S4.3.2 and Proposition~4.6]{Yun}. Yun compares with a motive there under the standard conjectures. We use the unconditional cohomological evaluation in (Y2) and construct the Chow projector below.
\item Inertia at \(1\) has a regular unipotent logarithm. See \cite[Proposition~4.2.1]{YunPreprint} and \cite[Proposition~5.3]{Yun}.
\item The geometric \(\ell\)-adic monodromy group is \(\widehat G\). See \cite[Theorem~4.3.1]{YunPreprint} and \cite[Theorem~5.7]{Yun}.
\item At each fixed coefficient prime Yun obtains rational specializations with full connected monodromy. See \cite[Propositions~4.4.1--4.4.2]{YunPreprint} and \cite[Propositions~5.8--5.9]{Yun}. The traces used below to obtain one set of simultaneous specializations are computed on the new Chow realization.
\end{enumerate}

\section{A Chow realization}
\label{sec:chow-carrier}

\subsection{Connected inertia}

We first record the geometric part of the stabilizer calculation in
Yun's cleanness proof. At each point of
\(\mathcal B\setminus\mathcal U\), the element \(z\) belongs to a
connected affine subgroup of the stabilizer. Yun stratifies the bundle stack by affine Weyl group double
cosets, called Birkhoff strata. On the open stratum he finds an
invariant coroot of a nonopen flag orbit whose
cocharacter does not lift to the covered level group. The inverse
image of the resulting one-dimensional torus is therefore a
connected double cover of that torus. It is contained in the flag
stabilizer and contains \(z\). On the remaining Birkhoff cells, the
stabilizer contains the lifted fixed torus from a proper Levi. The
same nonlifting criterion applies, since the Weyl group of the
proper Levi does not contain the ambient \(-1\).
These are the pointwise stabilizer statements proved in
\cite[\S\S2.5.3--2.5.4]{YunPreprint}.

We use the compactification consequence in the following form.

\begin{lemma}[Connected boundary inertia]\label{lem:connected-inertia}
Suppose that
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item \(\mathcal B\) is a smooth algebraic stack in characteristic zero with affine diagonal, a dense open \(BA\) for a finite constant group \(A\), and a central inertia section \(z\) of order two whose restriction to \(BA\) corresponds to the central element also denoted by \(z\);
\item at every geometric point of the complement, \(z\) lies in a connected affine subgroup of the stabilizer;
\item \(Y\) is smooth projective, \(Y^\circ=Y\times_{\mathcal B}BA\) is dense, and \(Y\to\mathcal B\) is smooth near \(Y\setminus Y^\circ\).
\end{enumerate}
The normalization \(q_0:X_0\to Y\) in the framed cover
and its smooth-functorial strong resolution \(q:X\to Y\) have the
following properties. Deck \(z\) on both boundary fibres is the
action of base inertia \(z\). In the genuine part, the proper direct
images of the constant sheaf on \(X_0\) and \(X\) are extension by zero
from \(Y^\circ\) of the same coefficient, the genuine part
of the local system of functions on the finite frame torsor.
This holds in both Betti and \(\ell\)-adic cohomology.
\end{lemma}

\begin{proof}
Pull back the framed atlas
\(\operatorname{Spec}K\to BA\) to obtain the finite \'{e}tale
\(A\)-torsor \(X^\circ\to Y^\circ\). Let \(X_0\to Y\) be the
normalization in this torsor and let \(q:X\to Y\) be its
strong functorial resolution. The normalization is finite and
resolution is by projective blowups. In particular \(X\) is
smooth projective and both maps agree with the torsor over
\(Y^\circ\).

To compare the two central actions, first perform these operations
over \(\mathcal B\), on a finite-type neighbourhood of the image.
Normalization in the framed atlas is finite representable.
Indeed the finite normalizations on a smooth atlas descend because
normalization commutes with smooth base change. Strong functorial
desingularization descends by the same smooth groupoid and commutes
with the smooth base change from \(Y\) near its boundary
\cite{Temkin}. An automorphism \(\gamma\) of a base object \(b\) acts on the fibre
over \(b\) by postcomposing the isomorphism from the image of a
lifted object to \(b\) with \(\gamma\). This gives the action of
the whole stabilizer, in families. For \(\gamma=z_b\) it gives an
automorphism over each smooth atlas of \(\mathcal B\), compatible
with descent. The other automorphism is deck \(z\), which acts by
changing the frame. Over \(BA\) the two actions are left and right
multiplication by the same central element of \(A\). They agree on
the normalization because it is reduced and separated over the
atlas and the framed part is dense. Functoriality then identifies
their lifts on the resolution. After pulling back by \(Y\) this
identifies deck \(z\) on each proper boundary fibre with the element
\(z_b\) in the connected subgroup of the stabilizer of its image
\(b\) in \(\mathcal B\).

A connected algebraic group acts trivially on the rational
cohomology of a complex proper variety. Over \(\mathbb C\) this
follows by a path from the identity to the given group element,
and over fields of characteristic zero the \(\ell\)-adic
statement follows by comparison and base change. Let \(\Lambda=\Q\) in Betti cohomology and
\(\Lambda=\Q_\ell\) in \'{e}tale cohomology. Proper base change
identifies the stalk of the genuine direct image at a geometric
boundary point with the genuine cohomology of its fibre. This
stalk is zero by the connected-group action. For either proper
model, localization for \(j_Y:Y^\circ\hookrightarrow Y\) now gives
\[
 (Rq_*\Lambda)^-\simeq
 j_{Y,!}\big((q|_{X^\circ})_*\Lambda\big)^- .
\]
Here \(j_{Y,!}\) is extension by zero and \(q\) denotes the
proper map of the model being used. In particular
the \({-}\)-part of the cohomology of \(X\) is the
corresponding compactly supported cohomology of \(X^\circ\).

\end{proof}

\subsection{The quasi-minuscule position and its vertex}

Fix one framed endpoint of the
one-ended Hecke fibre at a point \(s\in C\). The projective
Schubert variety of position at most \(\theta\) has two strata,
the exact position and the vertex of the identity modification.
Blowing up the vertex gives a smooth projective variety \(Y_s\),
a projective-line bundle over the highest-root flag \(\mathcal F\),
with exceptional divisor \(\mathcal F\) of dimension \(d-1\)
\cite[\S3.2.7]{YunPreprint}, \cite[Lemma~2.1.14]{Zhu}. The vertex is the quasi-minuscule minimal singularity in \cite{MOV}. On exact position
the map to the unfixed endpoint stack is smooth. Indeed the
exact-position Hecke correspondence is smooth over either
endpoint, as can be seen after a smooth trivialization of the
bundle on the modification disc. Fixing the opposite frame is
base change by the finite \'{e}tale atlas of the open gerbe. The
exceptional divisor over the identity modification maps into
that gerbe. Hence all hypotheses of the compactification
lemma apply, and give \(X_s\to X_{0,s}\to Y_s\). The second
framing action is induced by automorphisms of the initially
chosen frame, and commutes with the first one. The same
construction over \(C_K\), using the relative Schubert blowup
and the absolute functorial resolution, gives a smooth
projective family after deleting finitely many parameters.

\begin{lemma}[The vertex projector]\label{lem:vertex}
The cellular Gysin maps at the framed copies of \(\mathcal F\) define a relative self-transpose Chow projector \(p_F\) commuting with the framing actions. On genuine cohomology its image is the contribution supported at the identity vertex in the decomposition theorem. Its complementary genuine image is the intersection-cohomology evaluation, with both framing actions.
\end{lemma}

\begin{proof}
There are finitely many copies of \(\mathcal F\) in \(X_s\), one for
each frame at the vertex. They are disjoint, and the covering
is finite \'{e}tale in their neighbourhood. Write \(i:\mathcal F\to X_s\)
for one of the copies and \(h=-c_1(N_{\mathcal F/X_s})\), which is ample.
The exceptional Tate projector can be constructed in Chow as
follows. For every even \(k\leq d\) use the classes
\[
 \begin{split}
 i_*\operatorname{CH}^{(k-2)/2}(\mathcal F)_{\Q}
       &\ \subset\operatorname{CH}^{k/2}(X_s)_{\Q},\\
 i_*\big(h^{d-k}\operatorname{CH}^{(k-2)/2}(\mathcal F)_{\Q}\big)
       &\ \subset\operatorname{CH}^{d-k/2}(X_s)_{\Q},
 \end{split}
\]
omitting negative exponents of the Chow grading and counting
the two subspaces just once when \(k=d\). Their pairing is given by
the self-intersection formula
\[
                         -\int_{\mathcal F}\alpha\beta h^{d-k+1}.
\]
The flag has cellular Chow groups, and this pairing is perfect
by hard Lefschetz. Choose dual Schubert-cycle bases. The sum
of the resulting Tate projectors, over all bases and copies of
\(\mathcal F\), is denoted by \(p_F\). The inverse matrices are computed by
degree pairings of algebraic cycles, so
\(p_F^2=p_F=p_F^t\) holds in rational Chow. Its construction
from an invariant subspace and its perfect pairing shows that
it commutes with both finite frame actions.

In type \(G_2\) there is one Schubert cell in each dimension of the
five-dimensional flag. For a copy of the flag put
\(\xi_j=i_*h^{j-1}\) for \(1\le j\le5\) and
\(\delta=\int_{\mathcal F} h^5\). Its term in the projector is explicitly
\[
              -\frac{1}{\delta}\sum_{j=1}^5 \xi_{6-j}\times\xi_j .
\]
Indeed all the complementary pairings \(\int_{X_s}\xi_{6-j}\xi_j\)
are \(-\delta\). The sum over the framed copies is invariant under
the two frame actions.

To identify the image, work first over the framing open of the Schubert fibre, including the vertex. Write \(i_v\) for the inclusion of the vertex and \(\rho\) for the map from the resolved framed space to that open. Each of the displayed Gysin classes is the image of a map \(i_{v,*}\Q(-j)[-2j]\to R\rho_*\Q\), with \(j\) its codimension in \(X_s\). This is the Gysin map for a class of degree \(2j-2\) on the exceptional divisor. The dual maps are restriction followed by intersection with the dual Schubert classes and trace on the flags. The composites are the perfect pairing matrices above. Thus the sum of the skyscraper complexes splits off from \(R\rho_*\Q\), and on total cohomology the splitting is precisely \(p_F\).

The punctured-cone Gysin sequence gives the unshifted intersection stalk in degrees \(k<d\) as \(H^k(\mathcal F)/hH^{k-2}(\mathcal F)\), with one copy for each frame over the vertex. The stalk is zero at and above \(d\). The ranks lost from the flag stalk are \(b_{k-2}(\mathcal F)\) in even degrees \(k\leq d\) and \(b_k(\mathcal F)\) in even degrees \(k>d\). These are the ranks of the skyscraper subcomplex already split off by the Gysin maps. The decomposition theorem, applied to the remaining, self-dual summand, therefore gives the intersection complex of the framed coefficient. In the genuine part Lemma~\ref{lem:connected-inertia} extends this calculation cleanly across the framing boundary. Yun's eigenidentity then puts the genuine complement in degree \(d\) and identifies it with the eigenvalue tensored with the regular frame bimodule. Localization identifies the image of compact supports from the exact framed open in degree \(d\) with the kernel of restriction to the exceptional flags, after taking the genuine part. By Poincar\'e duality on the flags this kernel is the orthogonal complement of the degree-\(d\) Gysin classes. Applying the scalar average therefore gives a surjection onto the projected middle cohomology. The flag classes extend in the family: they are Schubert classes for a trivialization on the modification disc with coordinate \(t-x\) after shrinking \(S\). The same matrices compute the relative compositions, since the positive-codimension Chow groups of \(S\) vanish.
\end{proof}

Yun's calculation gives an extraspecial group \(A\): the centre
and commutator subgroup are both \(\langle z\rangle\) and
\(A/\langle z\rangle\) is elementary abelian. The square form sends
\(v\in A/\langle z\rangle\) to the element \(q(v)\) of \(\F_2\) such
that a lift of \(v\) squares to \(z^{q(v)}\). It is half the
normalized coroot norm modulo two \cite[Lemma~2.3.2]{YunPreprint}.
In type \(G_2\) the two
simple coroots have squared lengths \(6,2\) and odd inner
product. Their lifts square to \(z\) and have commutator \(z\).
Thus \(A=Q_8\), the quaternion group of order eight, and
\(D_A=(-1,-1)_\Q\) is the rational quaternion algebra with degree
\(m=2\).
In type \(E_8\) the group has order \(2^9\). In the coordinate
model of the \(E_8\) lattice, the vectors
\[
 (1,1,1,1,0,0,0,0),\quad (1,1,0,0,1,1,0,0),\quad
 (1,0,1,0,1,0,1,0),\quad 2e_1
\]
span a maximal totally singular subspace. They have norm four
and pairwise even inner products. The first three independent
reductions have no nonzero sum of uniform parity, whereas
vectors in twice the lattice have uniform parity. Also
\(2e_1\) is nonzero modulo twice the lattice. The square form
is therefore split. A hyperbolic basis gives a central product
of four copies of the dihedral group of order eight, and the
tensor of their two-dimensional genuine rational modules
gives \(D_A=\operatorname{Mat}_{16}(\Q)\), with \(m=16\).

Under Yun's eigenvalue formula the two frames give the regular
bimodule of \(D_A\), tensored with the eigenvalue. Let \(e\)
be the product of the negative central idempotent for the
first frame and the diagonal \(A\)-average. This is a
self-transpose group-algebra projector. On \(D_A\) it projects
onto the identity line by \(u\mapsto m^{-1}\operatorname{Trd}(u)1\),
where \(\operatorname{Trd}\) is the reduced trace, given by matrix
trace over a splitting field. The identity line is the image used
in Yun's scalar realization. Put \(z_1=(z,1)\), and let \(\chi_W\)
be the character of \(W\). The idempotent is
\[
 e=\frac{1-z_1}{2|A|}\sum_{a\in A}(a,a)
   =\frac{m}{|A|^2}\sum_{a,b\in A}
                          \chi_W(ab^{-1})(a,b).
\]
Here \(\chi_W(1)=m\), \(\chi_W(z)=-m\), and \(\chi_W\) vanishes away from the centre. This gives the factor \(m\) in the normalized version of the character formula in \cite[\S3.3.2]{YunPreprint}, \cite[\S4.3.2]{Yun}. The formula over a splitting field of \(D_A\) gives the same rational projector. Consequently
\[
             \pi_s=e(1-p_F)\in\CH^d(X_s\times X_s)_{\Q}
\]
is a rational Chow idempotent. It extends relatively because both factors do. The scalar evaluation of the intersection complex identifies \((X_s,\pi_s)(d/2)\) with Yun's quasi-minuscule system for Betti and each \(\ell\)-adic realization. The eigenvalue identity used here is (Y2), before the conditional motivic comparison in (Y6). Coefficient descent of this identification follows from the rational scalar line. For two rational realizations isomorphic after a scalar extension, invertible intertwiners form a nonempty open in the rational vector space of intertwiners, and hence contain a rational point. This proves Theorem~\ref{thm:hodge}\textup{(1)}. On \(X_s\), \(p_F\) controls the vertex Tate classes and the other genuine frame components are copies of the same quasi-minuscule block after splitting the frame algebra. The \(z\)-positive part is outside the statement for \(X_s\).

\section{Satake correspondences and their supports}
\label{sec:satake-cycles}

For a spherical position \(\nu\) put
\(d_\nu=\dim\Gr_\nu^\circ=\langle2\rho_G,\nu\rangle\).
We use intersection complexes with shift \(d_\nu\) on the exact
position and without the weight-zero Tate normalization.
Write \(F_{\leq\nu,s}\) for the one-ended Hecke fibre over the
open bundle orbit with the other endpoint framed. Taking a second
frame gives a finite cover. The subscript \(\mathrm{sc}\) means
evaluation with the genuine coefficient and removal of the frame
factor. On the doubly framed cover it is the scalar projector \(e\).
Let \(E_{\nu,s}\) be the fibre at \(s\) of the eigen local system
for \(\IC_\nu\) before the weight-zero twist. Its weight is \(d_\nu\).
Write \(R\Gamma_c\) for derived cohomology with compact support.
Yun's eigenvalue identity says
\begin{equation}\label{eq:eigenidentity}
 R\Gamma_c(F^{\mathrm{fr}}_{\leq\nu,s},\IC_\nu)_{\mathrm{sc}}=E_{\nu,s}[0].
\end{equation}
The notation includes the pullback of \(\IC_\nu\) by the position map and the finite frame coefficient. We use the order in which \(\eta\leq\nu\) means that the \(\eta\)-stratum lies in \(\Gr_{\leq\nu}\). For geometric Satake we use \cite{Lusztig,Ginzburg,BD,MV,Zhu}.

\begin{lemma}[The exact-position source]
\label{lem:exact-position-source}
There is a surjection
\begin{equation}\label{eq:exact-source}
 H_c^{d_\nu}(F^{\circ}_{\nu,s},\Q)_{\mathrm{sc}}\longrightarrow E_{\nu,s}.
\end{equation}
The genuine projected groups on the left vanish in degrees \(>d_\nu\).
\end{lemma}

\begin{proof}
Induct on the finite set of positions below \(\nu\). On a smaller exact position \(\eta<\nu\), the stalk bound for intermediate extension is
\[
 \mathcal H^{j}(\IC_\nu|_{\operatorname{Gr}_\eta^\circ})=0
 \qquad (j\geq-d_\eta).
\]
These stalk cohomology sheaves are constant on the position. In fact, the positive loop group acts transitively and its stabilizer is connected, with connected parabolic quotient and pro-unipotent congruence kernel. Pullback to the Hecke space preserves this constancy apart from the indicated frame coefficient. The induction hypothesis and the hypercohomology spectral sequence for each stratum therefore give zero compactly supported hypercohomology in degrees \(\geq0\) on the boundary. Localization and \eqref{eq:eigenidentity} give the surjection in degree zero, as well as the asserted vanishing above zero, for the exact stratum with shift \(d_\nu\).
\end{proof}

\begin{lemma}[Top convolution cycles]
\label{lem:top-satake-cycles}
Fix \(n\geq1\), set \(D=dn\), and let \(\mu\) occur as a highest
weight in the \(n\)-fold tensor of the quasi-minuscule representation.
We regard \(\mu\) also as a dominant coweight of \(G\) by duality.
Put \(c=(D-d_\mu)/2\). All \(d_\lambda\) are even because
the coweight lattice of \(G\) in these two types is the coroot
lattice, on which \(\rho_G\) has integral values.
The top relative components of the ordered convolution over
\(\Gr_\mu^\circ\), on the locus where every step has position \(\theta\),
give a rational basis of the Satake multiplicity space
\(\operatorname{Hom}(\IC_\mu(-c),\IC_\theta^{\star n})\).
Their closures have dimension \(d_\mu+c\).
\end{lemma}

\begin{proof}
At the vertex the shifted stalk of \(\IC_\theta\) is in degrees
\(\leq-2\). Indeed the Gysin sequence of the punctured cone over
the highest-root flag identifies its odd cohomology with kernels of
multiplication by the ample flag class. Hard Lefschetz on the flag
of dimension \(d-1\) gives vanishing in odd degrees through \(d-1\).
The intermediate-extension truncation removes degrees at least \(d\).
On the exact position the coefficient is constant in degree \(-d\).

Consider a fibre of convolution over a point of \(\Gr_\mu^\circ\).
On a stratum with \(k>0\) identity steps, deleting them embeds the
locus in the shorter convolution fibre. Semismallness bounds its
dimension by \((d(n-k)-d_\mu)/2\). The coefficient has upper
cohomological degree \(-d(n-k)-2k\), so its compactly supported
hypercohomology vanishes in degrees at least \(-d_\mu-1\).
Localization identifies the fibre cohomology in degree \(-d_\mu\)
with the top compactly supported cohomology on the exact-step locus.

For the corresponding map with support, work over the open of the terminal Schubert union where \(\operatorname{Gr}_\mu^\circ\) is closed. Write \(f\) for the convolution map there, \(i\) for this closed stratum and \(j\) for the open of exact steps upstairs. The stalk calculation is induced by the map from \(Rf_*j_!\Q[D]\) to \(\IC_\theta^{\star n}\). Dualizing gives the isomorphism on the corresponding degree of \(i^!\) from \(\IC_\theta^{\star n}\) to \(Rf_*Rj_*\Q[D]\), with the purity twists on both sides. On the smooth exact-step space the preimage of the terminal stratum has components of codimension \(c\). Their fundamental classes are the degree-\(2c\) classes with support in that preimage. Proper base change for \(i^!\) and the counit \(i_*i^!\to 1\) identify them with the supported maps in question. On the semisimple Satake complex the degree \(-d_\mu\) of \(i^!\) receives exactly the \(\IC_\mu\) summands, by strict cosupport. This identifies the supported maps with the top-component basis of the multiplicity space, by the semismall comparison \cite{MV,dCM}. For the structure constants and top components see \cite{Haines}. The relative dimension is \(c\), so the closures have dimension \(d_\mu+c\).
\end{proof}

Let \(U_\nu=F_{\nu,s}^\circ\) denote the exact two-framed fibre at the
chosen parameter. In particular \(U_0=A\) is the fibre of two frames of
the identity modification. We identify scalar cohomology with the
eigenvalue by the evaluation map, as follows. Over a splitting field of \(D_A\), put
\(B_{\nu,s}=H_c^0(F^{\mathrm{fr}}_{\leq\nu,s},\IC_\nu)^-\).
The eigensheaf evaluation identifies \(E_{\nu,s}\) with the subspace
of \(B_{\nu,s}\) fixed by diagonal \(A\). Write
\(\iota_{\nu,\mathrm{sc}}\) for this inclusion. Under the two frame
actions a diagonal invariant is a central vector for the
\(D_A\)-bimodule structure: the left and right actions of
each \(a\in A\) agree on it. Since \(D_A\) splits as
\(\operatorname{End}(W)\), the matrix-unit decomposition of a
bimodule gives the isomorphism
\[
 \Psi_\nu:\operatorname{End}(W)\otimes E_{\nu,s}\longrightarrow
 B_{\nu,s},\qquad
 \Psi_\nu(B\otimes x)=B\cdot\iota_{\nu,\mathrm{sc}}(x).
\]
Here \(F^{\mathrm{fr}}_{\leq\nu,s}\) denotes the two-framed open in
positions at most \(\nu\), including its lower positions. The scalar
coordinate is \(x\mapsto\Psi_\nu(1\otimes x)\). In particular
\(1\in E_{0,s}\) gives the genuine character \(\chi_W\) as a
function on \(U_0\), since evaluation of the tensor unit on the
sheet \(g\in A\) is the action of \(g\) on \(W\).
The rational scalar line in each bimodule is the image of \(e\).

For a component \(Z\) of Lemma~\ref{lem:top-satake-cycles}, let
\(\sigma_Z:\IC_\mu(-c)\to \IC_\theta^{\star n}\) denote the supported
fundamental-class morphism determined there, normalized using the
reduced component with multiplicity one. Let \(E_s(\sigma_Z)\) denote its
eigenvalue map, with the iterated Hecke isomorphism used to identify
the target with \(E_{\theta,s}^{\otimes n}\). Write
\(\epsilon_\mu:H_c^{d_\mu}(U_\mu,\Q)_{\mathrm{sc}}\to E_{\mu,s}\) for
the map \eqref{eq:exact-source} in the specified scalar coordinate.
Let \(\iota_\theta:E_{\theta,s}\to V_s\) be the comparison with
the projected middle cohomology. In this comparison the
map from the genuine exact position to the intersection eigenvalue
is an isomorphism in degree \(d\): for the quasi-minuscule position
the discarded vertex stalk is in degrees at most \(-2\), so neither
of the two boundary groups in the degree-zero comparison contributes.

\begin{proposition}[Framed transfer of the top components]
\label{prop:framed-transfer}
Put \(D=nd\) and \(c=(D-d_\mu)/2\). The locus \(Z\) with all
intermediate bundles in the open gerbe, and with all frames
adjoined, defines an algebraic graph cycle \(\Gamma_Z\) closed in
\(U_\mu\times U_\theta^n\), of dimension \(d_\mu+c\) if nonempty.
Let \(j_\mu:U_\mu\hookrightarrow Y_{\mu,s}\) be an open immersion
into a smooth projective compactification, and let
\(\overline\Gamma_Z\) be the closure in \(Y_{\mu,s}\times X_s^n\).
The map \(j_{\mu,!}\) on cohomology is the map from compactly
supported cohomology of the open to cohomology of the compactification
induced by extension by zero. For
\(a\in H_c^{d_\mu}(U_\mu,\Q)_{\mathrm{sc}}\), the cycle's
projected action on the extension-by-zero image of \(a\) is
\[
 (\pi_s^{\otimes n})_*[\overline\Gamma_Z]_*j_{\mu,!}a
  =m^{1-n}\,\iota_\theta^{\otimes n}
        \bigl(E_s(\sigma_Z)\,\epsilon_\mu(a)\bigr)
       \quad\text{in }V_s^{\otimes n}(c).
\]
On the right the map \(E_s(\sigma_Z)\) is written with the Tate twist
moved to its target. The formula also holds at \(\mu=0\), with
\(Y_{0,s}=U_0=A\) and scalar input \(\chi_W\) for the unit.
\end{proposition}

\begin{proof}
\emph{The graph.}
After all frames have been inserted, each step is an arrow from the
fixed framed object to itself. Its ordered composition defines a
morphism from \(U_\theta^n\) to the bounded two-framed fibre
\(F^{\mathrm{fr}}_{\leq n\theta,s}\). This fibre is separated, since it
is finite over the open of a projective Schubert fibre on which the
second endpoint belongs to the gerbe. In \(U_\mu\times U_\theta^n\)
the condition that the composed arrow equal the indicated terminal
arrow is the inverse image of the diagonal of this separated fibre.
It is therefore closed. Within this inverse image \(\Gamma_Z\) is
the inverse image of the closed component \(Z\) in the exact-step,
exact-terminal convolution, restricted to the open where the
intermediate bundles lie in the gerbe. The finite frame pullback
preserves its cycle multiplicities. This proves the claimed closedness
and shows that the restriction of the projective closure to the open
product is precisely \(\Gamma_Z\).

\emph{Compactly supported evaluation.}
Retain the two outer frames and apply the
Hecke eigenidentity successively to each tail of the chain. The output
on the intermediate bundle is the clean extension from the open gerbe;
hence extension by zero from chains with that intermediate bundle in
the gerbe induces the same compactly supported map. Iterating gives the
restriction to all intermediate bundles in the gerbe. It commutes with
the supported class morphism by naturality of the evaluation and open
base change. Pulling back by the finite torsors of the internal frames
identifies the resulting map with its pullback onto the product of
one-step framed fibres. The pullback is the inclusion of invariants;
normalized finite trace is its inverse on invariants.

More explicitly, restrict the supported class map to the open of
the full convolution with exact steps, and then forget supports on
the target. Base change for the counit identifies this restriction
with the fundamental class on the inverse image of the
terminal stratum. On its locus with all frames this class, paired with
a compactly supported class from the terminal exact fibre and a
compactly supported class on the product of steps, is the pairing
with \([\Gamma_Z]\). Indeed the first class pulls back by the map
recording the composite arrow, and the second by the map recording
the steps. The exterior product has compact support on the graph
because the graph is closed in the open product. This is the
pullback and product formula for the fundamental class with support,
with the terminal map represented by its graph. Thus the pairing
computes the evaluation of \(\sigma_Z\) after the exact-terminal map
\(\epsilon_\mu\). These operations can be performed on bounded
Hecke spaces with a finite level for the positive loops; the
comparison with the Betti diagram respects all pullbacks, supported
counits and finite traces.

\emph{Trace normalization.}
Over a splitting field, choose a basis \(w_1,\ldots,w_m\) of \(W\)
with dual basis \(w_1^\vee,\ldots,w_m^\vee\). Write
\(E_{ab}=w_a\otimes w_b^\vee\) for the matrix units. At each internal
frame insert the coevaluation \(\sum_i w_i^\vee\otimes w_i\),
the tensor corresponding to the identity of \(W\). Naturality
of the monoidal evaluation \textup{(Y2)} gives for a terminal
matrix \(B=E_{ab}\) the matrix factor
\[
 C_n(E_{ab})=
 \sum_{i_1,\ldots,i_{n-1}}
 E_{ai_1}\otimes E_{i_1i_2}\otimes\cdots\otimes E_{i_{n-1}b}.
\]
This is the inclusion of the internal invariants, with the outer
matrix identified via \(\Psi_\mu\). Taking normalized traces on
the \(n\) output slots gives
\(m^{-n}\operatorname{Tr}(B)1^{\otimes n}\). Taking \(B=1\)
gives \(m^{1-n}\).

At the unit position the same factor can be computed directly in the
finite frame coefficient. Choose compatible reference frames along
the chain, with the final frame transported from the initial one by
the composite. Write \(g_i\in A\) for the successive frame-comparison
labels in these coefficient coordinates and \(\rho_W\) for the
representation of \(A\) on \(W\). The pullback of the unit
function \(\chi_W\) is
\(\operatorname{Tr}(\rho_W(g_1)\cdots\rho_W(g_n))\). It is in the
negative eigenspace for the central involution acting in any slot.
The scalar projector in each slot averages the conjugation of \(g_i\)
over \(A\). Schur's lemma gives
\[
 \frac{1}{|A|}\sum_{a\in A}\rho_W(ag_i a^{-1})
       =\frac{\chi_W(g_i)}{m}\,1 .
\]
The independent averages thus give
\(m^{1-n}\prod_i\chi_W(g_i)\) in the finite frame coefficient.
This is the normalized trace on each coefficient slot, so it is
independent of the compatible frame coordinates.
The characters and scalar projectors are rational, so this
calculation also applies when \(D_A\) requires a splitting field.

\emph{Passage to the compactification.}
Take compactly supported tests on \(U_\theta^n\) whose
extension-by-zero images span the Poincar\'e dual of the projected
target. These exist by Lemma~\ref{lem:vertex} and
K\"unneth. Pairing the projective closure with the extension by
zero of \(a\) and these tests gives the open pairing just computed:
restriction of the closure gives the open graph, and extension by
zero commutes with the exterior product and integration on the
closed ambient varieties. Nondegeneracy on the projected target
proves the displayed equality.
\end{proof}

\begin{proposition}[Algebraic maps of optimal degree]
\label{prop:optimal-satake-maps}
Let \(X_s\) be the smooth projective carrier of dimension \(d\). Write
\(V_s=\pi_sH^d(X_s,\Q)\) for the image of its projector.
For each \(\mu\) as in Lemma~\ref{lem:top-satake-cycles} there are smooth projective sources \(Y_{\mu,s}\) of dimension \(d_\mu\) and rational algebraic cycles in
\[
 \CH^{d_\mu+c}(Y_{\mu,s}\times X_s^n)_{\Q}
\]
whose projected maps
\[
 H^{d_\mu}(Y_{\mu,s},\Q)\longrightarrow V_s^{\otimes n}(c)
\]
have images whose sum contains the full \(\mu\)-isotypic part. At \(\mu=0\) the cycles
represent all transported \(\widehat G\)-invariant tensors.
\end{proposition}

\begin{proof}
Use a smooth projective compactification of \(U_\mu\), component by component. Proposition~\ref{prop:framed-transfer} gives graphs whose dimension is \(d_\mu+c\), hence also of codimension \(d_\mu+c\) in the product. On inputs from compactly supported cohomology of the exact source, the projected maps span the Satake multiplicity space tensored with the eigenvalue by the surjection in Lemma~\ref{lem:exact-position-source} and the basis in Lemma~\ref{lem:top-satake-cycles}. For the identity position, the source is finite and the scalar input is the character \(\chi_W\), a rational zero-cycle. The resulting classes are all the invariant tensors.
\end{proof}

\section{Hodge classes and coniveau}
\label{sec:hodge-coniveau}

\begin{proposition}[The Hodge group]\label{prop:hodge-group}
At a Hodge-generic parameter the Hodge group of \(V_s^0=V_s(d/2)\) is the split group \(\widehat G\) over \(\Q\).
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:optimal-satake-maps}, every invariant tensor of the faithful quasi-minuscule representation gives an algebraic class at each point. For \(E_8\) these include the Killing form and Lie bracket, with the bracket written as a cubic by duality. The stabilizer of the bracket is \(E_8\), since the diagram has no outer automorphism.

In type \(G_2\) we use an invariant nondegenerate symmetric form \(b\) on the seven-dimensional representation \(V_7\) and a nonzero invariant alternating three-form \(\varphi\). To see their stabilizer, write \(\alpha,\beta\) for the short and long simple roots of \(\widehat G\) in this paragraph. The weights of \(V_7\) are \(0\) and the six short roots \(\pm\alpha,\pm(\alpha+\beta),\pm(2\alpha+\beta)\). The weights of \(\bigwedge^2 V_7\) are the long roots once, the short roots twice and zero three times. Hence
\begin{equation}\label{eq:g2-exterior}
                  \bigwedge\nolimits^2 V_7=V_7\oplus\mathfrak g_2.
\end{equation}
The symmetric square is the sum of the trivial representation and
the representation of highest weight \(2\omega_1\), where \(\omega_1\)
is the fundamental weight of the short simple root. Its dimension
is \(27\) by the Weyl dimension formula. Together with
\eqref{eq:g2-exterior} this gives a one-dimensional space of invariant
trilinear forms. Contracting the alternating map
\(\bigwedge^2 V_7\to V_7\) with \(b\) gives its nonzero element.
Transpositions are conjugate and act by \(-1\) on this line, so the
form is alternating.

The Lie stabilizer of \((b,\varphi)\) lies in \(\mathfrak{so}(V_7,b)\) and contains \(\mathfrak g_2\). The complement in \eqref{eq:g2-exterior} is irreducible. The full orthogonal Lie algebra does not fix a nonzero three-form, as is seen over an algebraic closure by diagonal orthogonal sign changes of determinant one. The Lie stabilizer is therefore \(\mathfrak g_2\). Any component of the stabilizer normalizes \(G_2\). Its action by conjugation is inner, and the centralizer on \(V_7\) is scalar. Of the two orthogonal scalars only \(1\) fixes \(\varphi\). Thus the stabilizer is \(G_2\).

For each type the Hodge group is contained in the indicated stabilizer. The generic Hodge group contains connected geometric monodromy by the fixed-part theorem \cite{Andre}, and Yun computes this monodromy to be \(\widehat G\) \cite[Theorem~4.3.1 and \S4.5.1]{YunPreprint}. This identifies the Hodge group at each Hodge-generic parameter.

The rational form given by the invariant tensors is split. The rational Betti monodromy around \(1\) supplies a regular unipotent in the stabilizer \cite[\S4.5.1]{YunPreprint}. The unique Borel containing it descends to \(\Q\). Both based root data have trivial diagram automorphism, so in these types quasi-splitness implies splitness.

\end{proof}

\begin{proposition}[Hodge level of a Satake constituent]\label{prop:hodge-level}
Let \(V^0\) be the variation with fibres \(V_s(d/2)\). For a split
maximal torus of \(\widehat G\), let \(\rho^\vee_{\widehat G}\)
be the half sum of its positive coroots. In a tensor power of
\(V^0\), the constituent of highest weight \(\mu\) has Hodge level
\(d_\mu\). Its Hodge multiplicities are the weight multiplicities
for this principal cocharacter.
\end{proposition}

\begin{proof}
Take the limiting mixed Hodge structure of \(V^0\) at \(1\) \cite{Schmid}. Its logarithm \(N\) is a regular nilpotent in the Lie algebra of \(\widehat G\) \cite[Proposition~4.2.1]{YunPreprint}. The regular nilpotent embeds in a principal
\(\mathfrak{sl}_2\). Its diagonal cocharacter acts on each root
space with weight twice the root height and splits the monodromy
weight filtration centered at zero \cite{Kostant,Schmid}.
Use this grading to identify the weight-graded vector space
with the original representation. The splitting is induced by a
cocharacter of \(\widehat G\), so it identifies the graded
invariant tensors with the original tensors. These graded
tensors are Hodge tensors because the original tensors define
flat morphisms of variations and hence morphisms of limiting
mixed Hodge structures. The Hodge circle on the graded limit,
which acts on type \((p,q)\) by \(u^{p-q}\) for \(u\in S^1\),
therefore lies in their stabilizer \(\widehat G\).
It commutes with \(N\), which lowers both Hodge indices by one.
The centralizer of a regular nilpotent has unipotent identity
component. A circle acting algebraically through this component
has trivial image. Thus each graded piece has only types
\((p,p)\), so the limit is Hodge--Tate.

The same calculation applies to each highest-weight summand of a tensor power. These summands are selected by \(\widehat G\)-invariant projectors, which are horizontal Hodge tensors by Proposition~\ref{prop:optimal-satake-maps}. The graded limiting Hodge filtration is given by the principal grading on that representation, and the ranks of the limiting filtration equal the nearby ranks. The longest Weyl element is \(-1\) in both root systems, so the top and bottom principal weights are opposite. The Hodge level of the highest-weight constituent \(\mu\) is \(2\langle\mu,\rho^\vee_{\widehat G}\rangle=d_\mu\) by duality of root data.

\end{proof}

For \(G_2\), the principal \(\mathfrak{sl}_2\) acts irreducibly on \(V_7\), and \(h^{a,-a}(V_s^0)=1\) for \(a=-3,-2,\dots,3\). For \(E_8\), write \(m(a)=h^{a,-a}(V_s^0)\). The adjoint decomposes under the principal \(\mathfrak{sl}_2\) with highest weights twice the exponents \(1,7,11,13,17,19,23,29\). For \(a>0\), \(m(a)\) is the number of exponents at least \(a\). Thus \(m(-a)=m(a)\) and the nonnegative entries are
\[
\begin{array}{c|ccccccccc}
\toprule
 a &0&1&2\text{--}7&8\text{--}11&12\text{--}13&14\text{--}17&18\text{--}19&20\text{--}23&24\text{--}29\\
\midrule
 m(a)&8&8&7&6&5&4&3&2&1\\
\bottomrule
\end{array}
\]
The sum over positive \(a\) is \(120\), giving rank \(248\), and \(h^{58,0}(V_s)=1\). In particular \(X_s\) has a nonzero holomorphic \(58\)-form. The same principal weight multiplicities occur in the computation of the irregular Hodge numbers of the Frenkel--Gross connection \cite[Theorem~1.1 and \S5.3]{QSS}; the calculation here uses the limiting mixed Hodge structure of Yun's variation.

The adjoint Hodge structures of the two generic Hodge groups have extremal types \((a,-a)\) with \(|a|=5,29\), respectively. In the \(G_2\) case the adjoint is the summand in \eqref{eq:g2-exterior}. These bounds exclude realization in the Hodge tensor category generated by weight-one cohomology and Tate twists. Indeed a Mumford--Tate group acting faithfully on weight-one cohomology has a Lie algebra inside the endomorphisms of that cohomology, so its Lie algebra and any quotient of it have types among \((-1,1),(0,0),(1,-1)\).

\begin{proof}[Proof of Theorem~\ref{thm:hodge}\textup{(2)}]
At a Hodge-generic point every rational Hodge class on \(V_s^{\otimes n}\) is therefore a \(\widehat G\)-invariant and is algebraic by the zero-source case of Proposition~\ref{prop:optimal-satake-maps}. For generalized Hodge, consider the \(\mu\)-isotypic part in degree \(D=dn\). Its maximal effective twist is \(c=(D-d_\mu)/2\). Each of the projected cycles in Proposition~\ref{prop:optimal-satake-maps} has dimension \(d_\mu+c\) on \(Y_{\mu,s}\times X_s^n\). Its projection to \(X_s^n\) has dimension at most \(d_\mu+c=D-c\). Thus its entire cohomological image is supported in codimension at least \(c\); this remains true after composing with the target projector, since the composite is a cycle of the same dimension. The sum of the cycle images contains the whole isotypic component. By semisimplicity, a nonzero projection of a sub-Hodge structure of coniveau at least \(c_0\) to that isotypic component has the extreme Hodge types of its irreducible constituent. Such a projection is possible only if \((D-d_\mu)/2\geq c_0\). Taking the union of the supports for those \(\mu\) proves the generalized Hodge conjecture for the projected tensor power. Transporting the correspondences to another algebraically split carrier preserves these bounds with the associated Tate twists.
\end{proof}

\section{Specializations over a number field}\label{sec:arithmetic}

We use the normalized weight-zero representation. For \(s\in S(K)\) let \(H_\ell(s)\) be the algebraic Zariski closure of its Galois image in \(\widehat G_{\Q_\ell}\). We work in the adjoint representation for the group test. By \eqref{eq:g2-exterior} in type \(G_2\) it is a summand of \(\bigwedge^2 V_7\). Its Galois-stable subquotients are de Rham at the places over \(\ell\), and weight zero at good places. These properties pass from the smooth proper realization to tensors and their subquotients. A finite extension of the ground field preserves the identity component of this closure. We enlarge \(K\) so that the finite frames and all defining carrier data of Theorem~\ref{thm:hodge} are defined over \(K\), and take \(K\) Galois over \(\Q\) for the specialization argument.

\subsection{A regular inertia element}
The family \(X\), the Chow projector, and the comparison with the geometric eigenvalue extend over an integral parameter open after excluding finitely many rational primes. We call the remaining primes admissible for the family. A parameter reducing to a puncture can have bad reduction at an admissible prime. For each remaining prime \(p\), the smooth proper model gives lisse \(\ell\)-adic realization of the projector over the integral open where \(p\ne\ell\). We may exclude primes where an extra point removed from \(S\) meets \(1\) modulo \(p\).

At a prime of \(K\) above such a \(p\), a section \(s\ne1\) specializing to \(1\) has inertia obtained by taking the contact-order power of horizontal inertia, up to conjugacy. Work at the strictly henselian neighbourhood of the point of the horizontal divisor at \(1\). For each finite quotient of the representation, a Kummer extension of the equation of the divisor kills horizontal inertia. The horizontal unipotent group is pro-\(\ell\), so the Kummer degree can be taken prime to \(p\). The ramified root model is regular. The finite cover is already \'{e}tale away from the horizontal divisor, including at the generic point of the special fibre there. Zariski--Nagata purity gives \'{e}taleness everywhere on the root model \cite[Exp.~X, Th\'eor\`eme~3.1]{SGAOne}. Pulling back to a section of contact order \(u>0\) gives the claimed \(u\)-th power of tame inertia, and passing to finite quotients gives the \(\ell\)-adic statement. This is the tame local calculation used in Yun's specialization argument \cite[Proposition~4.4.2]{YunPreprint}, \cite[Appendix~A]{DR}. Yun's horizontal unipotent at \(1\) is regular. Its positive contact-order powers have the same regular nilpotent logarithm up to a nonzero scalar. The finite set of excluded residue characteristics comes from the algebraic models and is independent of \(\ell\).

\begin{lemma}[Reductivity at rational parameters]\label{lem:reductivity}
Let \(s\in S(K)\cap\Q\). Suppose that \(s\) has positive contact with \(1\) at an admissible prime \(p\ne\ell\) which splits completely in \(K\). Then \(H_\ell(s)^\circ\) is reductive and contains a principal \(\PGL_2\) over \(\overline{\Q}_\ell\).
\end{lemma}

\begin{proof}
For these two types Yun's weight-zero representation at a rational parameter is defined on \(\Gal(\overline{\Q}/\Q)\) \cite[Theorem~3.2.2(2)--(4)]{YunPreprint}, \cite[Theorem~4.2]{Yun}. Its restriction to \(\Gal(\overline K/K)\) is the normalized realization of the Chow projector. The faithful quasi-minuscule representation is therefore de Rham at the places above \(\ell\) over \(K\), and therefore Hodge--Tate over \(\Q\) by finite descent for Hodge--Tate representations \cite[Chapter~III, Appendix~A.1, Corollary~2]{SerreAbelian}. Every algebraic representation of \(\widehat G\) is a summand of sums of tensors in the faithful representation and its dual, and is Hodge--Tate. Yun's proof of reductivity uses the local algebraicity of rank-one Hodge--Tate characters \cite[Appendix~A.6]{SerreAbelian}. Outside finitely many primes \(p'\) the representations are unramified. Their weights are zero because powers of the eigenvalues of Frobenius at \(p'\) occur at a place of \(K\) on the normalized smooth proper realization, where purity applies \cite[Theorem~1.6]{DeligneWeil}. At the contact prime \(p\), the local field \(K_v\) at a chosen place above \(p\) is \(\Q_p\). The calculation above gives tame inertia with a generator mapping to a regular unipotent on the representation over \(\Q\). Thus Yun's reductivity proposition over \(\Q\) applies directly \cite[Proposition~4.4.1]{YunPreprint}, \cite[Proposition~5.8]{Yun}. Restriction to \(K\) preserves the identity component of the Zariski closure.
\end{proof}

\subsection{A Frobenius criterion for full monodromy}
Fix a coefficient prime \(\ell_0\). Yun's specialization theorem
provides a rational parameter \(s_0\in S\) with connected
\(\ell_0\)-adic monodromy \(\widehat G\), because it holds for
rational parameters away from a thin set \cite[\S4.4]{YunPreprint}.
Passing to \(K\) keeps this identity component. For an element
of \(\widehat G\) use the characteristic polynomial on its Lie
algebra in the adjoint action. It depends only on the element's
semisimple part. We require the following property.
\begin{equation}\label{eq:witness}
 \begin{gathered}
  \text{\(1\) has multiplicity \(\operatorname{rk}\widehat G\). All other eigenvalues}\\
  \text{are pairwise distinct and different from \(1\).}
 \end{gathered}
\end{equation}
This is a nonempty Zariski open condition: after dividing the
adjoint polynomial by \((T-1)^{\operatorname{rk}\widehat G}\),
the remaining polynomial must have nonzero discriminant and
nonzero value at \(T=1\). In a maximal torus the adjoint
eigenvalues off the toral subalgebra are the root values, and
the desired inequalities exclude finitely many proper closed
subsets of the torus. In the \(\ell_0\)-adic image, the condition holds on a
nonempty open set for the congruence topology, stable under
conjugation. Chebotarev gives a set of positive density of good
rational primes \(q\) that split in \(K\) and have a prime above
them at which the Frobenius for \(s_0\) satisfies
\eqref{eq:witness}. To impose splitting, use the finite Galois
quotient over \(\Q\) obtained by adjoining the conjugates of the
finite congruence quotient over \(K\). A conjugacy class in this
quotient lifting the chosen congruence class and restricting to
\(1\) on \(K\) suffices.

The condition is independent of the coefficient prime. At a
good place above \(q\) the model and the projector specialize to
a smooth projective variety \(X_q\) and a projector \(\pi_q\)
over \(\F_q\). Let \(F_q:X_q\to X_q\) be the \(q\)-power Frobenius
morphism, whose pullback is geometric Frobenius on cohomology.
For \(j\geq1\) let \(t_j\) be the trace of this pullback to the
\(j\)-th power on the normalized quasi-minuscule realization.
It is \(q^{-jd/2}\) times the intersection number of the diagonal
with the correspondence obtained by composing the transpose
graph of \(F_q^j\) with \(\pi_q\). In the cohomological convention
the transpose graph acts by pullback. The trace formula computes
the alternating trace, and the only projected degree is the
even degree \(d\), so its sign is positive \cite{KatzMessing}. In type \(E_8\) this is already the adjoint trace.
In type \(G_2\) the adjoint trace in the same power is
\[
                         \frac{t_j^2-t_{2j}}{2}-t_j
\]
by \eqref{eq:g2-exterior}. Newton's identities therefore give
the adjoint characteristic polynomial independently of \(\ell\ne q\)
in both cases. Sections congruent at \(q\) have the same reduction
and hence the same polynomial.

Let \(P\) be a principal \(\PGL_2\), the subgroup determined
by a principal \(\mathfrak{sl}_2\). Its centralizer in \(\widehat G\)
is trivial. An element of the centralizer commutes with a regular
principal cocharacter and hence lies in its maximal torus. It
also fixes the principal nilpotent, which has a nonzero component
on each simple root, so every simple root is one on the element.
Both groups have trivial centre. A connected reductive subgroup
containing \(P\) therefore has trivial connected centre and is
semisimple. It equals \(P\) or \(\widehat G\).
For \(E_8\), this is the principal-subgroup classification used by
Yun \cite[Theorem~4.3.1]{YunPreprint}, using the classification of Dynkin and its regular-unipotent formulation \cite{Dynkin,SaxlSeitz,FrenkelGross}. For \(G_2\), the principal
decomposition of \(\mathfrak g_2\) consists of the three-dimensional
subalgebra and an irreducible eleven-dimensional complement. Thus
no intermediate Lie algebra is stable under the principal subgroup.
In both groups the normalizer of \(P\) is \(P\), since every
automorphism of \(P\) is inner and its centralizer is trivial.
Thus if \(H_\ell(s)^\circ=P\), the whole group \(H_\ell(s)\)
lies in \(P\).

The irreducibles in the principal decomposition of the adjoint
have dimensions \(2b+1\), with \(b\) an exponent \cite{Kostant}. The exponents are
\[
 \begin{array}{c|l}
 G_2 & 1,5\\
 E_8 & 1,7,11,13,17,19,23,29 .
 \end{array}
\]
The positive root heights in \(G_2\) are \(1,1,2,3,4,5\), which
give the first row. On a principal module of dimension \(2b+1\), a torus
element of \(P\) acts with eigenvalues \(u^{-b},u^{-b+1},\ldots,u^b\),
where \(u\) is its value under the root character of the adjoint
rank-one group. The root character is faithful on this torus.
In both rows of the table there are at least two modules with
\(b\geq1\), so \(u\ne1\) occurs at least twice for a
nonidentity semisimple element of \(P\). The identity also fails \eqref{eq:witness}.
Together with the regular inertia test this forces
\(H_\ell(s)^\circ=\widehat G_{\Q_\ell}\).

\subsection{Density and Tate cycle classes}
We use the following case of the density theorem of Baldi, Binyamini and Urbanik \cite[Definition~6.3 and Theorem~6.6]{BBU}. A \(K\)-geometric integral variation has a \(K\)-model of its filtered algebraic bundle with connection, obtained by direct sums, direct factors, tensor products and iterated extensions from polarizable variations of smooth proper cohomology over \(K\). Over an open of \(\Pm^1_K\), the positive integers in the open that are Hodge generic for such a variation have natural density one. Here the ambient variation is \(R^d X_*\Z\) modulo torsion, with a relative polarization and its filtered algebraic de Rham realization over \(K\). The rational projector is horizontal, is defined in the relative Chow group over \(K\), and induces a projector on the filtered bundle with connection. The image has a full integral lattice by intersection with the torsion-free ambient lattice. One can apply the density theorem to the ambient variation itself: Hodge genericity for the ambient variation implies Hodge genericity in the summand cut out by the rational Hodge projector.

\begin{proof}[Proof of Theorem~\ref{thm:tate}]
We use a finite Chinese remainder computation. Given any set of primes \(\mathcal P\) with divergent reciprocal sum and one specified residue class at each, a density-one set of positive integers meets the specified residues at two or more primes. Indeed for a finite subset \(J\) of \(\mathcal P\) the density of the complementary set for these primes is
\[
       \prod_{p\in J}(1-p^{-1})
              \left(1+\sum_{p\in J}(p-1)^{-1}\right).
\]
Put \(u_J=\sum_{p\in J}p^{-1}\).
The displayed number is at most \(e^{-u_J}(1+2u_J)\), which tends
to zero and bounds the upper density of failing the full test.

Apply the computation first to the good primes split in \(K\) with residue \(s\equiv1\), and then to the Chebotarev witness primes with \(s\equiv s_0\). Omit the finitely many primes at which \(s_0\) has a denominator. For every integer in the resulting density-one set, at least one prime witnessing each test survives the exclusion of \(\ell\), for every \(\ell\). It follows that the normalized realization has full \(\widehat G\) image in the sense of Zariski closure at every \(\ell\). Apply the density theorem to obtain Hodge genericity. Take the intersection of the resulting density-one sets for the two groups and their Hodge-genericity conditions. It is still of density one.

The algebraic correspondences for the \(\widehat G\)-invariant tensors provide a spanning family of cycle classes on each power at these parameters. Under comparison these classes lie in the invariants for the identity component of the \(\ell\)-adic group, after taking a finite field of definition. The invariant dimensions on the Betti and \(\ell\)-adic sides agree, since both groups act through the same quasi-minuscule representation of \(\widehat G\). Thus the same cycles span the Tate classes. For a Galois-invariant class over \(K\), choose a finite Galois extension over which a finite spanning list of cycles is defined, and replace its elements by their normalized traces. This is an averaging operation on algebraic cycles. Algebraic cycles constructed over \(\C\) can also be descended to \(\overline K\) for this purpose by spreading over a finite-type \(\overline K\)-base and specializing in its smooth open, which preserves their classes in the fixed variety. The argument uses \(\Q_\ell\)-linear combinations of these rational cycle classes and proves the assertion over \(K\).

\end{proof}

\section{The motivic Galois group}\label{sec:serre}

\begin{lemma}[Descent of invariant classes]\label{lem:descent}
At every Hodge-generic parameter \(s\in S(K)\), the rational Hodge tensors of the weight-zero summand have algebraic representatives over \(K\).
\end{lemma}

\begin{proof}
Put \(M=(X_s,\pi_s)(d/2)\). A Hodge tensor in a tensor construction on \(H_B(M)\) is fixed by the generic Hodge group because \(s\) is Hodge generic. It is therefore fixed by the geometric Betti monodromy on the corresponding construction over \(S(\C)\). Relative Betti--\'etale comparison carries this invariant subspace, after scalar extension to \(\Q_\ell\), to the invariant subspace for geometric \(\ell\)-adic monodromy. Yun identifies the Zariski closure of the geometric image with the split \(\widehat G_{\Q_\ell}\). The arithmetic representation of the same \(\pi_1(S)\) takes values in that group by the group-valued Hecke construction \cite[Theorem~1.2 and Proposition~4.5]{Yun}, \cite[Theorem~1.2.1 and Theorem~3.2.2]{YunPreprint}. Hence the class is fixed by \(\pi_1(S)\), and in particular by the Galois group acting at \(s\).

The invariant-cycle construction supplies an algebraic representative over \(\C\). After spreading and specializing over \(\overline K\) it has a representative over a finite extension of \(K\) with the same Betti class. The normalized transfer from that extension has the given \(\ell\)-adic class since the class is Galois fixed. Comparison identifies its Betti class with the original rational tensor. The argument applies also to constructions with duals, using the nondegenerate invariant pairing.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:serre}]
Fix a Hodge-generic \(s\in S(K)\) and let \(M\) be as above. In the rigid idempotent-complete category generated by \(M\) modulo Betti homological equivalence, realization is faithful by definition and full by Lemma~\ref{lem:descent}. Fullness on tensor powers gives fullness on their summands. In particular every Hodge projector in the generated Hodge category comes from an algebraic correspondence modulo homological equivalence. This identifies the two categories.

The same equivalence holds for numerical motives on the generated category. A nonzero Hodge morphism \(f\) has a reverse morphism \(f^\dagger\), the adjoint for polarizations. It is a rational Hodge morphism, and \(\tr(f^\dagger f)>0\) follows from the positive Hermitian forms given by the polarizations and the Weil operators. The reverse morphism is algebraic over \(K\) by fullness. Its algebraic degree pairing with \(f\) therefore detects \(f\) modulo numerical equivalence. Homological equivalence implies numerical equivalence, and passing to direct summands preserves this comparison \cite{Jannsen}. All tensor powers, duals and summands here are in even cohomological parity because \(d\) is even. The exchange correspondence thus gives the unsigned symmetry on Betti realization. With this symmetry, Tannaka duality identifies the group with the stabilizer of all the Hodge tensors on the faithful weight-zero summand \cite[Theorem~2.11 and Proposition~2.20]{DeligneMilne}. That stabilizer is the split \(\widehat G\) computed in Proposition~\ref{prop:hodge-group}. The field \(K\) defines the frames and the Chow projector and suffices for the existence sought in Serre's question over a number field. When adjoining the Tate motive, one obtains the additional weight factor \(\mathbb G_m\).
\end{proof}

\begin{corollary}\label{cor:mixed}
Mixed products of the two summands satisfy the Hodge and
generalized Hodge conjectures at individually Hodge-generic
parameters, which may be different for the two types. At a
common parameter from Theorem~\ref{thm:tate}
they satisfy the Tate conjecture for every \(\ell\). The sum
of the two weight-zero motives then generates a numerical
category with group \(G_2\times E_8\).
\end{corollary}

\begin{proof}
The joint connected Hodge group projects onto the two groups.
They are simple of distinct types, so the two projection kernels
and Goursat's lemma give the product. Invariant tensors are
external products of the algebraic tensors on each summand.
For a constituent in the product with tensor lengths \(a\) and
\(b\), take the product of the two smooth projective sources
from Proposition~\ref{prop:optimal-satake-maps}. Its dimension is
the sum of the two Hodge levels, so the support computation
in Section~\ref{sec:hodge-coniveau} gives the required coniveau.
On the specified arithmetic parameters Goursat also gives the
product for the connected \(\ell\)-adic group. The same cycle
class and trace argument proves mixed Tate and fullness over \(K\).
The trace pairing identifies the numerical and homological
categories generated by the direct sum.
\end{proof}

\section{The inherited Chow summand on resolutions}
\label{sec:resolutions}

In type \(E_8\) the framing algebra splits over \(\Q\). We use the dihedral action on a degree-four del Pezzo surface to realize the genuine frame module with Tate coefficients. Quotienting the product of four such surfaces with the framed model leaves the adjoint block and a Tate part.

\begin{theorem}[The inherited adjoint summand]\label{thm:resolution-summand}
After a finite extension of the field of construction, the projective quotient \(Z_s\) constructed below has dimension \(66\), and its rational geometric motive is a pure Chow motive with decomposition
\[
 M(Z_s)\ \simeq\ T_s^{\mathrm{Tate}}\ \oplus\
          \bigl((X_s,\pi_s)\otimes\Lef^4\bigr)^{\oplus256}
\]
for a Tate motive \(T_s^{\mathrm{Tate}}\). On every smooth projective resolution \(r:R\to Z_s\) the fundamental diagonal gives an adjoint section of \(M(r)\) and hence an exact Chow projector with image \(M(Z_s)\). Its construction is compatible with products and with further smooth birational refinements. In particular the inherited adjoint summands in \(H^{66}(R,\Q)\) satisfy the Hodge assertions of Theorem~\ref{thm:hodge} at the corresponding complex parameters. At the parameters of Theorem~\ref{thm:tate} the Tate assertion holds over any finite extension of \(K\) over which the resolution and the summand are defined, with the weight-zero twist \((33)\). Restriction to that field preserves the connected \(\ell\)-adic monodromy.
\end{theorem}

\begin{lemma}[Genuine motives and the framing boundary]\label{lem:motivically-clean}
Under the hypotheses of Lemma~\ref{lem:connected-inertia}, the resolution induces \(M(X)^-\simeq M(X_0)^-\) by proper pushforward.
\end{lemma}

\begin{proof}
A finite-order point \(a\) of a connected affine group \(H\) acting on a variety acts trivially on its rational geometric motive. After a finite field extension the point lies in a split torus of \(H\). In \(M(\mathbb G_m)=\mathbf 1\oplus\mathbf 1(1)[1]\) the second component of a point is its unit class in the multiplicative group of the field tensored with \(\Q\). The classes of roots of unity vanish there. Tensoring shows that the maps of \(a\) and the identity point agree on the split torus. The action map then identifies the induced endomorphisms, and finite transfer descends the equality.

The inertia comparison of Lemma~\ref{lem:connected-inertia} identifies the odd actions on each geometric boundary fibre of the two proper models with such finite-order points. Proper base change in Beilinson motives gives zero pullback of each odd direct image at these geometric points. To pass from a geometric point to its residue field, use continuity and finite transfer: a vanishing constructible object over the algebraic closure vanishes after a finite extension, and the original object is a rational summand of its pullback and pushforward. The point pullbacks are conservative by \cite[Propositions~4.3.17 and 14.3.1]{CisinskiDeglise}. Hence both odd direct images are extensions by zero from the common framed open. The map of the two models is the identity there. Proper pushforward to the ground field, or equivalently the dual of the resulting comparison on cohomological motives, gives the isomorphism in the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:resolution-summand}]
\emph{The Tate donor.}
Let \(T\) be the smooth intersection of
the quadrics \(\sum_{i=1}^5 x_i^2=0\) and
\(a(x_1^2-x_2^2)+b(x_3^2-x_4^2)=0\), with \(ab(a^2-b^2)\ne0\).
The dihedral involutions \((12)(34)\) and sign change of
\(x_1,x_3\) have commutator changing the signs of the first
four coordinates. The rational Chow motive of \(T\) is Tate
after a finite extension of \(K\). In degree two, the
differences of the two rulings at the five rank-four quadrics
of the pencil form an orthogonal basis of the hyperplane
orthogonal to the polarization. Their squares are \(-4\),
as seen by the double cover of the smooth quadric obtained
by projecting from its vertex. The full coordinate sign
group acts by distinct characters on the five differences.
The dihedral centre is negative on the first four and
positive on the fifth. The two generating involutions act
trivially on the fifth difference, since their determinants
on the four coordinates of that quadric are \(+1\) and their
similitude multipliers have square \(1\). It follows that the
centre-positive motive is Tate with trivial dihedral action,
and the negative motive is two copies of the genuine
two-dimensional module tensored with the Lefschetz motive.

\emph{The quotient motive.}
Let \(D_8\) denote the dihedral group of order eight. Let
\(J_A\) be the kernel of the central product \(D_8^4\to A\),
which identifies the four central involutions. Set
\(P_{\mathrm{dP}}=T^4/J_A\) and \(Z_s=(X_{0,s}\times P_{\mathrm{dP}})/A\)
for the diagonal action using the deck frame on \(X_{0,s}\),
that is, the action of the frame at the varying endpoint. Rational finite quotient
transfer identifies the motive of a proper finite quotient
with the invariants. At the relative cohomological level
this follows by proper base change and localization, since
the reduced geometric fibres are transitive finite orbits
and their invariants are the unit. The \(J_A\)-average selects
the all-positive and all-negative tensors on \(T^4\).
Thus the positive part \(T_+\) of \(M(P_{\mathrm{dP}})\) is Tate with
trivial \(A\)-action, and its negative part is sixteen copies
of \(W\otimes\mathbb L^{4}\), where \(\mathbb L\) is the
Lefschetz motive. In particular
\[
 M(Z_s)
 \simeq (h(Y_s)\otimes T_+)
     \oplus
     \bigl(((h(X_s)^-\otimes W)^A)\otimes\mathbb L^4\bigr)^{\oplus16}.
\]
For the first term \(X_{0,s}/A=Y_s\), and \(h(Y_s)\) is Tate by the projective bundle formula over the split cellular flag. For the second term use Lemma~\ref{lem:motivically-clean}. This realizes \(M(Z_s)\) as a pure rational Chow motive.

\emph{Splitting on a resolution.}
The fundamental diagonal induces duality on this motive.
Indeed \(f:\widetilde Z_s=X_s\times T^4\to Z_s\) is proper
generically finite. Its pushforward is the quotient projection on
the summands just displayed. Write \(P\) for the corresponding
projector on \(h(\widetilde Z_s)\). On the \(Y_s\) factor its
self-transpose projector is the transpose-graph and graph
composition divided by the degree of \(X_s\to Y_s\).
The remaining projectors are finite group averages.
Thus \(P\) is self-transpose. The restricted diagonal on
its image still gives a perfect duality, since the images of
\(P\) and \(1-P\) are orthogonal for the duality of
\(h(\widetilde Z_s)\). The pushforward of the fundamental diagonal is
\[
 (f\times f)_*\Delta_{\widetilde Z_s,*}[\widetilde Z_s]
    =\deg(\widetilde Z_s/Z_s)\,\Delta_{Z_s,*}[Z_s],
\]
where the degree is the sum over the components dominating \(Z_s\).
The left side is the perfect diagonal tensor transported from the
image of \(P\), since \(M(f)=M(f)P\). Dividing it by the nonzero degree
gives the fundamental diagonal of \(Z_s\) and therefore a perfect
duality in degree \(66\).

Now let \(r:R\to Z_s\) be any smooth projective resolution.
Under the two fundamental dualities the cycle identity
\[
              (r\times r)_*\Delta_{R,*}[R]=\Delta_{Z_s,*}[Z_s]
\]
is precisely \(M(r)M(r)^t=1\). Since the target is pure,
full faithfulness of rational Chow motives in geometric
motives makes \(M(r)^tM(r)\) an exact Chow idempotent on \(R\).
The vertex correction contributes Tate motives. The two frame actions on the corrected odd motive give an action of
\[
 D_A\otimes D_A^{\mathrm{op}}=\operatorname{End}(W\otimes W^\vee),\qquad D_A=\operatorname{Mat}_{16}(\Q).
\]
By matrix units the corrected motive is \(W\otimes W^\vee\) tensored with the image of the scalar projector \(\pi_s\). Each copy of the negative donor \(W\otimes\Lef^4\) contracts the deck frame with \(W\) under \(A\)-invariants. This leaves \(\dim W=16\) copies of \((X_s,\pi_s)\otimes\Lef^4\). The sixteen donor copies give the multiplicity \(256\). With the field of construction enlarged so the donor is split, all the remaining terms are Tate. A rational primitive matrix idempotent and a rank-one idempotent on the donor multiplicity space select one copy if desired.
For any projector \(p_Z\) so fixed on \(Z_s\),
the same section and retraction give the exact idempotent
\(M(r)^t p_Z M(r)\) on \(R\). These identities are compatible
with products and with further smooth birational refinements.
They make the chosen \(E_8\) Chow summand available on every
resolution through the same construction. Its realization lies in
\(H^{66}(R,\Q)\), and its normalization is obtained by twisting by
\((33)\). Its powers inherit the Hodge and Tate statements of
Theorems~\ref{thm:hodge} and~\ref{thm:tate}. For generalized Hodge, compose the
correspondences from Proposition~\ref{prop:optimal-satake-maps}
with the inclusion into the resolution. The source still has
dimension \(d_\mu\), and the correspondence to \(R^n\) has
codimension \(d_\mu+(66n-d_\mu)/2\). Projecting its support to
\(R^n\) gives the required coniveau \((66n-d_\mu)/2\).
The complementary cohomology may depend on the blowup centres.
\end{proof}

If the carrier has a singular point, blow up a point of a resolution
lying over it. The exceptional divisor is \(\Pm^{65}\).
Any smooth projective variety \(B\) of
dimension at most \(64\) has a birational model in this projective
space, by generic projection onto \(\Pm^{\dim B+1}\). Embedded
resolution and elimination of indeterminacy give a smooth centre
over the exceptional space with a birational morphism to \(B\).
Blowing up this centre adds a motive containing \(h(B)\otimes\Lef\).
Thus the complement can contain arbitrary smooth projective motives of these dimensions, introduced by modifications over a single point.

\begin{remark}[The two \(E_7\) positions]\label{rem:e7-positions}

Yun constructs the normalized adjoint \(\ell\)-adic \(E_7\) system over \(\Q\) \cite[Theorem~1.2 and \S4.4.4]{Yun}. In the framed construction an individual odd central character takes values in \(\Q(i)\). The two central characters take the values \(i\) and \(-i\) on the order-four central lift, and the projector for either is defined over \(\Q(i)\) \cite[\S4.3.2 and (4.16)]{Yun}. The degree-two flag support and its other cellular Gysin classes are treated by Lemma~\ref{lem:vertex} in the adjoint position, using that coefficient field for the scalar comparison. The sum of the two central-character projectors is rational.

Patrikis constructs the central-torus lift over \(\Q(i)\) and realizes its minuscule rank \(56\) eigenvalue with motivic coefficients \(\Q(i)\) \cite[Theorems~1.4 and 6.1 and Proposition~6.2]{Patrikis}. The minuscule Schubert variety is smooth, so the connected-inertia comparison applies without a vertex subtraction. The carrier is in cohomological degree \(27\), with weight normalization supplied by the central torus. We have used the even quasi-minuscule grading and a principal-subgroup dichotomy in the proofs for \(G_2\) and \(E_8\). For \(E_7\), these comparisons isolate the geometric carrier and the framing projector over the specified coefficients.
\end{remark}

\section*{AI use disclosure}

The core mathematical constructions in this article originated with GPT~6.2~sol, which also assisted with drafting and editing the manuscript.

\end{document}